\documentclass[11pt,a4paper]{article}
\usepackage[margin=29mm,top=27mm,bottom=28mm,headheight=16pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{xcolor,booktabs,fancyhdr}
\definecolor{ink}{HTML}{152F43}
\definecolor{petrol}{HTML}{096760}
\usepackage[colorlinks=true,linkcolor=petrol,citecolor=petrol,urlcolor=petrol]{hyperref}
\hypersetup{pdftitle={Definite contrast and robust binary printing in inverse lithography},
pdfauthor={Daniel Cahill (research direction), OpenAI Codex (mathematics and manuscript)}}
\fancypagestyle{first}{\fancyhead{}}
\newtheorem{thm}{Theorem}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}

\newcommand{\sect}[1]{\section[#1]{\color{ink}#1}}

\newcommand{\Z}{\mathbb Z}
\newcommand{\ind}{\mathbf 1}
\newcommand{\im}{\mathrm i}

\newcommand{\norm}[1]{\lVert#1\rVert}
\begin{document}
\fontsize{10.95}{15.6}\selectfont
\thispagestyle{first}
\noindent{\color{petrol}\sffamily\bfseries INVERSE PROBLEMS \quad / \quad MATHEMATICAL OPTICS}\par
\vspace{7pt}
\noindent{\fontsize{23}{26}\selectfont\bfseries\color{ink}
Definite contrast and robust binary\\[2pt] printing in inverse lithography\par}
\vspace{8pt}
\noindent{\large Daniel Cahill \quad\textnormal{\small Research direction}}\par
\noindent{\small Mathematics and manuscript developed with OpenAI Codex}\par
\vspace{6pt}
\noindent{\color{petrol}\rule{\linewidth}{0.8pt}}
\medskip

\noindent\textbf{Abstract.}
Granik conjectured that the signed intensity quadratic program for inverse masks
is indefinite. We give positive and negative definite instances with both bright and
dark pixels. In the positive case the unique contrast optimum is opaque, even though
a binary mask prints the target exactly over a nonzero process window. A finite
Fourier concentration bound explains the discrepancy. We prove it persists with
a clear circular pupil, uniformly over an infinite sequence of grid sizes, and give
a different family with bright fractions approaching the sharp supremum of one
half. The smallest example used here admits an exact real-arithmetic proof in Lean~4.

\sect{The conjecture and the two losses}
In the published reproduction of \emph{Fast Pixel-Based Mask Optimization for
Inverse Lithography}, Granik writes \cite[para.~0067]{G},
\begin{quote}\itshape
\textquotedblleft We conjecture that the problem (39) belongs to the class of indefinite QP.\textquotedblright
\end{quote}
Paragraph 0066 defines indefiniteness by the presence of both positive and negative
eigenvalues. Equations (34)--(39) use a passive mask, aerial intensity $I_m$,
a binary ideal image $\ind_B$ and, in the unweighted case,
\[
 w=1-2\ind_B,\qquad
 \min_{\norm{m}_\infty\le1} F_B(m),\qquad
 F_B(m)=\sum_x w(x)I_m(x)=m^*Q_Bm .
\]
We address the assertion that this formulation forces indefiniteness, even requiring
$\varnothing\ne B\ne G$ as in the discussion of ideal coherent imaging. The source
specifies no probability law, genericity condition or fixed numerical pupil. With
perfect relay optics $Q_B=\operatorname{diag}(w)$ indeed has both signs.
Our examples keep the unit weights and change the optics.

For every passive complex mask in this grid model, $0\le I_m\le1$, so the aerial $\ell^1$
error is exactly $|B|+F_B(m)$. The printed pattern at dose $D>0$ and threshold
$t>0$ is $\{x:D I_m(x)>t\}$. Granik distinguishes this objective in paragraph
0063. We compare the two by proving strict printing margins for the very targets
whose contrast minimizers fail. No convention at equality affects the separation.

\newpage
\sect{A pupil, a source and a concentration bound}
Use the periodic grid $G=(\Z/n\Z)^2$ of $N=n^2$ sites. Write
$\chi_q(x)=\exp(2\pi\im q\cdot x/n)$ and
$\widehat f(q)=N^{-1/2}\sum_x f(x)\overline{\chi_q(x)}$.
The character sum vanishes at every nonzero frequency by geometric summation.
Thus this transform is unitary. Let $P\subset G$ consist of $k>0$ pupil
frequencies. At each $\xi\in P$ we allow an arbitrary phase factor $a_\xi$ of
modulus one. The impulse response and image are
\begin{align}
 h_a(x)&=N^{-1}\sum_{\xi\in P} a_\xi\chi_\xi(x),&
 E_{s,a}(x)&=\sum_y h_a(x-y)m(y)\chi_s(y),\notag\\
 I_{m,a}(x)&=k^{-1}\sum_{s\in P}|E_{s,a}(x)|^2 .\label{eq:I}
\end{align}
The source has equal incoherent weights on the pupil points. Expanding the
squares gives the stationary bilinear law of \cite[eq.~(5)]{G}, with factors
$h_a(x-y)\overline{h_a(x-z)}J(y-z)$ multiplying $m(y)\overline{m(z)}$,
where $J(v)=k^{-1}\sum_{s\in P}\chi_s(v)$. This is a positive semidefinite
mutual intensity with $J(0)=1$. All sums use counting measure.

\begin{lem}\label{lem:opt}
For $\norm{m}_\infty\le1$ one has $0\le I_{m,a}(x)\le1$. For any mask,
\[
 \sum_x I_{m,a}(x)
 =\frac1k\sum_{\eta\in G}c(\eta)|\widehat m(\eta)|^2,\qquad
 c(\eta)=|\{s\in P:s+\eta\in P\}|.
\]
If every field with Fourier support in $P$ satisfies
$\sum_{x\in B}|f(x)|^2\le\lambda\sum_x|f(x)|^2$ with $\lambda<1/2$, then
\begin{equation}\label{eq:positive}
 F_B(m)\ \ge\ (1-2\lambda)\frac{\min_\eta c(\eta)}k\norm m_2^2 .
\end{equation}
\end{lem}
\begin{proof}
For fixed $x$, summing over all $s\in G$ bounds $kI_{m,a}(x)$ above by
$N\sum_y |h_a(x-y)m(y)|^2\le N\norm{h_a}_2^2=k$ by Parseval.
The field has Fourier transform
$\ind_P(\xi)a_\xi\widehat m(\xi-s)$, with the multiplier understood as
zero off the pupil. Summing its squared norm over $s\in P$ gives the formula.
Apply the concentration inequality to each field and subtract twice the
energy on $B$ from its total.
\end{proof}

The best single-field constant is the squared norm of the restricted inverse
Fourier matrix with rows $B$ and columns $P$. Bounding it by the sum of
squared entries gives $\lambda\le |B|k/N$, a standard concentration
estimate of the type studied in \cite{DS}. The actual fields share one mask.
A single-field bound is sufficient and need not be necessary. Equation
\eqref{eq:positive} is uniform in all pupil phases.

\medskip
\noindent\textbf{The exact test for shared masks.}
Let $T$ map the mask to the stack $(E_{s,a}/\sqrt k)_{s\in P}$, and
let $R_B$ restrict each component to $B$. If $\min c>0$ the stack
is injective. For $U=T(T^*T)^{-1/2}$ one then has
\[
 (T^*T)^{-1/2} Q_B (T^*T)^{-1/2}
     =\mathrm{Id}-2(R_BU)^*(R_BU).
\]
Thus $Q_B$ is positive definite exactly when $\norm{R_BU}^2<1/2$.
It is indefinite precisely when the squared singular values, including
zeros on the input space, straddle $1/2$ strictly. This follows by the
invertible change of variables in the displayed identity.

\newpage
\sect{A definite matrix with a printable target}
\begin{thm}\label{thm:small}
On the $4\times4$ grid, take the seven pupil points on the two coordinate
axes, and one bright pixel $B=\{b\}$. For every phase choice, $Q_B\succeq
\frac1{28}\mathrm{Id}$. For the complementary target $Q_{G\setminus B}
\preceq-\frac1{28}\mathrm{Id}$. At focus, $m=\ind_B$ prints $B$ exactly
at $t=1/10$ for every $9/10\le D\le11/10$. The same doses work for
$m=\ind_{G\setminus B}$ printing the complement at $t=1/2$.
\end{thm}
\begin{proof}
A singleton captures at most $7/16$ of a field's energy. A shift
$\eta=(u,v)$ with both entries nonzero carries $(-u,0)$ and $(0,-v)$
into the pupil. If one entry vanishes a full axis survives.
Thus $c(\eta)\ge2$, and \eqref{eq:positive} gives $(1-14/16)2/7=1/28$.
Complementation negates all weights.

At focus all $a_\xi=1$. Character summation gives
\[
 K(x,y)=4\ind_{\{x_1=y_1\}}+4\ind_{\{x_2=y_2\}}-1,\qquad
 h_1(x-y)=K(x,y)/16,\quad J(x-y)=K(x,y)/7 .
\]
The two axes share their origin, accounting for the subtraction.
For a single transmitting pixel each field is $h_1(x-b)\chi_s(b)$.
The constant mask produces $\chi_s(x)$ since $s\in P$. Subtracting the
single-pixel field therefore gives the complement field.
\begin{center}
\begin{tabular}{@{}lccc@{}}
\toprule
Site & $K(x,b)$ & $I_{\ind_B,1}$ & $I_{\ind_{G\setminus B},1}$\\
\midrule
$b$ & $7$ & $49/256$ & $81/256$\\
One matching coordinate & $3$ & $9/256$ & $\ge 169/256$\\
Neither coordinate & $-1$ & $1/256$ & $\ge 225/256$\\
\bottomrule
\end{tabular}
\end{center}
The last two bounds use the reverse triangle inequality. Multiplying the
bright lower bounds by $9/10$ and dark upper bounds by $11/10$ gives
the stated strict inequalities.
\end{proof}

\medskip\noindent\textbf{Consequences.} The positive case has the unique minimizer $m=0$ on both the passive box
and its binary subset. It misses the entire target. The negative case also
violates indefiniteness and has a nonzero minimizer by compactness and strict
negativity away from zero. This addresses the possibility of discarding
instances with a trivial optimum.

\medskip\noindent\textbf{A control with both signs.} For the same pupil at focus, taking two adjacent bright
rows instead gives contrasts $-1/4$ and $1/4$ for a transmitting pixel
inside and outside those rows. Indeed its own row receives $76/256$ and
each other row receives $12/256$, by the table. Both signs can occur.

\medskip\noindent\textbf{Stability.}
The eigenvalue bound gives an open set of examples. Indeed any Hermitian
perturbation of operator norm less than $1/28$ preserves strict positivity.
The finitely many strict dose-endpoint inequalities are also open in the
optical coefficients. In particular sufficiently small redistributions
of source weight among the seven points preserve definiteness and printing.
This observation concerns the signed objective. The exact no-overshoot
argument in Lemma~\ref{lem:opt} used uniform source weights.

\newpage
\sect{A uniform process window with a circular pupil}
The preceding example uses an unusual pupil. We next use a clear disk and
a periodic array of transmitting pixels. Here a bound by the number of
bright pixels times the pupil fraction eventually exceeds one. Counting
frequencies that agree on the bright sites gives the required stronger estimate.

\begin{thm}\label{thm:disk}
Let $5\mid n$ and $n\ge250$. Use centered frequency representatives and set
\[
 P=\{\xi:|\xi|_2\le 9n/25\},\qquad
 B=\{x:x_1\equiv x_2\equiv0\pmod 5\}.
\]
For every choice of pupil phases,
$Q_B\succeq\mathrm{Id}/6{,}250{,}000$.
There exists a threshold $t_n>0$ such that $m=\ind_B$ prints $B$
for every dose and phase array satisfying
\[
 |D-1|\le 1/200{,}000,\qquad
 \max_{\xi\in P}|a_\xi-1|\le 1/200{,}000 .
\]
The unique blank optimum persists for the worst signed contrast
over these settings and for any positive weighted average.
\end{thm}

\noindent\textbf{Frequency count.}
Let $H=(n/5)(\Z/5\Z)^2$ in $G$. Two characters agree on $B$ exactly
when their indices differ by a member of $H$. For a field supported
in frequency on $P$, orthogonality on $B$ gives
\begin{equation}\label{eq:alias}
 \sum_{x\in B}|f(x)|^2=\frac1{25}
 \sum_{C\in G/H}\left|\sum_{\xi\in P\cap C}\widehat f(\xi)\right|^2 .
\end{equation}
Thus the largest number of pupil points in any one coset, divided by
25, is the exact concentration constant. Cauchy--Schwarz gives the bound,
and equal coefficients on a largest intersection attain it.

\begin{lem}\label{lem:count}
Every closed disk of radius $9/5$ contains at most twelve integer lattice
points.
\end{lem}
\begin{proof}
Translate and reflect to put its center $(x,y)$ in $[0,1/2]^2$.
The only possible rows are $-1,0,1,2$. By horizontal chord lengths
they contain at most $3,4,4,2$ integers, respectively.
For rows $-1$ and $2$ the lengths are at most
$2\sqrt{(9/5)^2-1}<3$ and $2\sqrt{(9/5)^2-9/4}<2$.
To reach thirteen points, row $-1$ would need three, one at horizontal
distance at least $1+x$. Row $1$ would need four, one at distance at least
$2-x$. But the two squared radii would sum to at least
\[
 (1+x)^2+(2-x)^2+(1+y)^2+(1-y)^2
 \ \ge\ 13/2\ >\ 2(9/5)^2 .
\]
This excludes simultaneous equality.
\end{proof}

\newpage
\noindent\textbf{Proof of Theorem~\ref{thm:disk}.}
In centered representatives each coset lies in a translate of
$(n/5)\Z^2$. Scaling by $5/n$ and applying Lemma~\ref{lem:count} gives
$\lambda\le12/25$ in \eqref{eq:alias}.

For each centered $\eta$, round $-\eta/2$ coordinatewise to a lattice
point $s_0$. Every lattice point of the square
$\norm{s-s_0}_\infty\le n/500$ has both $s$ and $s+\eta$ in the pupil,
since both lengths are at most
\[
 \frac{\sqrt2 n}{4}+\frac{\sqrt2}{2}+\frac{\sqrt2 n}{500}
 <\frac{9n}{25}\qquad(n\ge250).
\]
The square has at least $(n/500)^2$ distinct points modulo $n$.
Since $k\le n^2$, \eqref{eq:positive} proves the matrix bound.

\medskip
\noindent\textbf{Separation at focus.}
The identity $m=\ind_B=25^{-1}\sum_{h\in H}\chi_h$ gives the field
\[
 E_{s,1}(x)=\frac{\chi_s(x)}{25}\sum_{h\in H:\ s+h\in P}\chi_h(x).
\]
Every source attains its maximum modulus simultaneously at all points of
$B$. Denote their common intensity by $L_n$. For sources with
$\norm s_\infty\le n/10$, the accepted orders include $0$ and both
coordinate generators of $H$, since $\sqrt2/10+1/5<9/25$.
At a site outside $B$ at least one generator contributes a nontrivial
fifth root of unity. For unit numbers $z_1,\ldots,z_l$,
\[
 l^2-\left|\sum_i z_i\right|^2=\sum_{i<j}|z_i-z_j|^2 .
\]
The pair with the zero order contributes at least $2-2\cos(2\pi/5)>1$.
These sources comprise at least $1/36$ of the total, since
$2\lfloor n/10\rfloor+1\ge n/6$ and $k\le n^2$.
Consequently $L_n-I_{m,1}(x)>1/22{,}500$ off $B$.
Take $t_n=L_n-1/45{,}000>0$.

\medskip
\noindent\textbf{Perturbations.}
Write $\delta=\max|a_\xi-1|$. Applying the all-source Parseval estimate
of Lemma~\ref{lem:opt} to the difference kernel gives
$k^{-1}\sum_s|E_{s,a}(x)-E_{s,1}(x)|^2\le\delta^2$,
where the sum here is over the actual sources. The two normalized vectors
have norms at most one. Hence
\[
 |D I_{m,a}(x)-I_{m,1}(x)|\le |D-1|+2\delta
 \le 3/200{,}000 <1/45{,}000.
\]
Every nonzero mask has uniformly positive signed contrast, even multiplied
by these doses. The blank mask has zero contrast at every setting. This
proves the robust assertions.\hfill$\square$

The phase window includes, for instance, $a_\xi=\exp(\im z|\xi|_2^2/(9n/25)^2)$
for $|z|\le1/200{,}000$. The constants certify a nonzero window in this
normalized model. They do not predict focus tolerances of a scanner.

\newpage
\sect{How dense can a counterexample be?}
For any pupil in \eqref{eq:I}, the all-ones mask gives $I\equiv1$,
because illumination at $s$ passes with unit modulus. Thus strict positive
definiteness requires $|B|/N<1/2$. We show this bound is sharp as a
supremum, even with exact binary printing. Here the process margin may
depend on $n$.

Return to the cross pupil $P=\{(u,v):u=0\ \text{or}\ v=0\}$.
For $n\ge 3$ we have $k=2n-1$ and $c(\eta)\ge2$ by the argument of
Theorem~\ref{thm:small}. Write the binary target as an $n\times n$ matrix
$M$ with all row and column sums $d$, where $0<d<n$. Put $p=d/n$ and
let $\sigma$ be the norm of $M$ restricted to the orthogonal complement of
the constant vector.

\begin{prop}\label{prop:cross}
The exact single-field concentration constant on $B=\{M=1\}$ is
$p+\sigma/n$. For the mask $M$ at focus,
\begin{equation}\label{eq:regular}
 k I_{M,1}(i,j)=(2n-7)p^2+2p+4pM_{ij}.
\end{equation}
In particular, when $p+\sigma/n<1/2$ the contrast is positive definite
for all phases. The mask prints at the midpoint of the two intensities
whenever $|D-1|+2\max_\xi |a_\xi-1|<2p/k$.
\end{prop}
\begin{proof}
Every pupil field has the form $f(i,j)=A_i+C_j$ with $\sum_j C_j=0$,
by splitting the Fourier support between the axes. Conversely all these
fields are allowed. Its total squared norm is $n(\norm A^2+\norm C^2)$
and the norm squared on $B$ is
\[
 d(\norm A^2+\norm C^2)+2\operatorname{Re}\langle A,MC\rangle .
\]
The cross term is at most $\sigma(\norm A^2+\norm C^2)$.
For $\sigma>0$ take a unit maximizing $C$ and $A=MC/\sigma$.
For $\sigma=0$ the ratio is always $p$.

Write $M=p+R$ entrywise. The pupil projection is the sum of row and
column averaging minus global averaging. For a source $(u,0)$ the field,
after division by $\chi_{(u,0)}(i,j)$, is
\[
 p+Z_u,\qquad
 Z_u=\frac1n\sum_l R_{lj}\exp(2\pi\im u(l-i)/n).
\]
Indeed the row average of $R$ vanishes and the modulated constant part
already lies in the pupil. Summation gives $\sum_u Z_u=R_{ij}$ and
$\sum_u|Z_u|^2=p(1-p)$ by Parseval. The vertical sources give the same
two sums. The common zero source contributes $p^2$ once, so
$kI=(2n-1)p^2+4pR_{ij}+2p(1-p)$. This gives \eqref{eq:regular}.
The perturbation estimate from Theorem~\ref{thm:disk} proves the last claim.
\end{proof}

\newpage
\begin{thm}\label{thm:density}
In the family \eqref{eq:I}, the supremum of bright fractions permitting a
positive definite contrast and exact binary printing on an open process
window is $1/2$.
\end{thm}
\begin{proof}
The upper bound follows from the constant mask. Let $q$ run through
sufficiently large primes, take $n=q^2$ and label the rows and columns
by pairs in $\mathbb F_q^2$ in any order. Choose a set $S\subset\mathbb F_q$
of size $s=\lfloor q/2-\sqrt q\rfloor$. Use the target
\[
 M_{(x,y),(u,v)}=\ind_{\{xu+y+v\in S\}} .
\]
For each choice of $u$ and element of $S$ there is exactly one $v$.
The analogous column count gives $d=qs$ and $p=s/q$.

For a fixed $a\in S$ let $L_a$ denote the matrix for the equality
$xu+y+v=a$. Two distinct rows with the same $x$ have disjoint support.
Rows with different $x$ share exactly one column, by subtracting the
two equations. Each row has $q$ entries equal to one. Hence for a
vector $z$ with zero sum,
\[
 \norm{L_a^*z}^2
   =q\norm z^2-\sum_x\left|\sum_y z_{x,y}\right|^2
   \le q\norm z^2 .
\]
Each $L_a$ and its adjoint preserve the zero-sum subspace, so
$\sigma\le s\sqrt q$ by the triangle inequality. Consequently
\[
 p+\sigma/n\le p(1+q^{-1/2})
 \le (1/2-q^{-1/2})(1+q^{-1/2})<1/2 .
\]
Apply Proposition~\ref{prop:cross} and take $q$ to infinity.
\end{proof}

\noindent\textbf{Extent of the construction.}
Replacing each entry by an $l\times l$ constant block leaves $p$ and
$\sigma/n$ unchanged. Indeed the enlarged matrix kills vectors summing
to zero on each block and acts as $lM$ on normalized block indicators.
The new cross pupil is taken at the enlarged grid size. Thus a density near
one half does not require every bright feature to consist of isolated pixels.

\medskip
\noindent\textbf{Why the objectives diverge.}
The signed loss rewards energy in the bright region only when it exceeds
the energy spent elsewhere. A threshold tests the ordering of intensities
pointwise. In \eqref{eq:regular} the bright and dark levels differ by
$4p/k$, however small that difference becomes. The drift of the midpoint
and the shrinking margin limit the practical interpretation of the density
theorem. The circular-pupil theorem gives a separate guarantee with a
uniform window at fixed density $1/25$.

\newpage
\sect{Verification and scope}
\noindent\textbf{Exact certificate.}
At focus in Theorem~\ref{thm:small}, $K^2=16K$ and $K_{xx}=7$.
For a real component $u$ of a mask, set
$V_s(x)=\sum_y K(x,y)K(s,y)u(y)$.
The identity $K^2=16K$ gives
$J(y-z)=\sum_s K(s,y)K(s,z)/112$.
The real component contributes $\sum_s V_s(x)^2/28672$ to the intensity,
and the two components add since the optical coefficients are real.
Cauchy--Schwarz applied to $16V_s=KV_s$ gives
$16|V_s(b)|^2\le7\sum_x |V_s(x)|^2$.
No nonzero mask is lost, since summing the kernel along either axis yields
$16$ times a coordinate delta and therefore
\[
 \sum_{l,t}V_{(l,j)}(i,t)=256u(i,j).
\]
The accompanying Lean proof verifies this argument, the bilinear identity,
passivity bounds, the counterexample to (39), the complementary sign and
the single-pixel dose inequalities. Its main declarations are
\texttt{Granik.granikCounterexample} and \texttt{Granik.not\_assertion39}.
The phase-uniform numerical lower bound, complementary printing margins,
and the infinite families are proved analytically here. A separate exact
Fourier and rational elimination check reconstructs the $16\times16$
matrix from source points.

\medskip
\noindent\textbf{Relation to other models.}
Rosenbluth et al.\ \cite[eqs.~(5)--(6)]{R} analyze bright and dark forms
under intensity constraints. We study a signed combination of such forms
in Granik's unconstrained-intensity objective. Rondi, Santosa and Wang
\cite[eqs.~(3.5)--(3.7)]{RSW} use thresholded sets and perimeter.
Chen and Liu \cite[Thm.~3.1]{CL} study split optimization with a smooth
resist, and Yang and Ren \cite[App.~A]{YR} use a hard threshold for
evaluation. Our result leaves their existence, algorithmic and empirical
claims unchanged. We make no assertion about generic industrial instances,
continuous wafer geometry or optimality of other inverse-mask solvers.

\medskip
\noindent\textbf{Authorship and AI use.}
Daniel Cahill directed the research. OpenAI Codex developed the mathematical
arguments, wrote the manuscript and generated the formal and arithmetic checks.
The results have not undergone independent human peer review.

\begingroup\fontsize{10}{11.8}\selectfont

\endgroup
\end{document}